\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo}
\usepackage{avant}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{thm}{Theorem}[section]

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\newcommand{\del}{\partial}
\newcommand{\CL}{{\mathcal L}}
\newcommand{\CA}{{\mathcal A}}
\newcommand{\E}{{\mathcal E}}
\renewcommand{\H}{{\mathcal H}}
\newcommand{\R}{{\mathbb R}}
\newcommand{\Q}{{\mathbb Q}}
\newcommand{\secc}{\operatorname{sec}}
\newcommand{\Span}{\operatorname{Span}}
\newcommand{\vol}{\operatorname{Vol}}
\newcommand{\id}{\operatorname{Id}}
\newcommand{\CG}{{\mathcal G}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}

\hypersetup{
  pdftitle={Positive sectional curvature on S2 x S2 via a rotation commutator},
  pdfauthor={Qingyun Zeng}
}

\begin{document}

\title[Positive sectional curvature on $S^2\times S^2$]
{Positive sectional curvature on $S^2\times S^2$\\
via a rotation commutator}
\author{Qingyun Zeng}
\subjclass[2020]{Primary 53C20}
\date{December 20, 2026. Revised December 22, 2026}
\keywords{Sectional curvature, Cheeger deformation, flat torus, second fundamental form}
\thanks{OpenAI Codex assisted with the construction and proofs, drafted
the manuscript and wrote the Lean formalization. Xean coordinated checks
of the case $r=\tau^{15}$. We used SymPy for algebraic checks and
Microsoft 365 Copilot for reviews.}

\begin{abstract}
We construct a two-parameter family $g_{\tau,r}$ of metrics on
$S^2\times S^2$. We first deform a Cheeger metric so that the planes
of zero curvature are exactly the tangent planes of one flat totally
geodesic torus. Let $J$ be the normal variation operator for its
second fundamental form and $u$ a longitude. For the second deformation
we apply the commutator $[J,u]$ to an ambient infinitesimal rotation.
A single trigonometric polynomial of degree two corrects both the
motion of the plane and its curvature. We obtain positive sectional
curvature for $0<|r|\leq c_0\tau^4$ and $\tau>0$ sufficiently small.
The minimum sectional curvature is $\frac{8}{9}r^2\tau^3+O(r^2\tau^4)$
uniformly in this range.
The metric is polynomial in the two parameters with rational function
coefficients over $\mathbb{Q}$ in the ambient coordinates.
We formalize Theorems~I and~II in Lean~4 with Mathlib.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}

Let $M=S^2\times S^2$. A classical problem of Hopf asks whether $M$
admits a Riemannian metric of positive sectional curvature. Brendle and
Hung answered this question affirmatively in \cite{BH}. In this paper
we give another construction. We are interested in how one can deform
a metric in a neighborhood of a flat torus when the plane of least
curvature is allowed to move with the metric.

Let us first consider the product of two unit round spheres, with
product metric $g_{\rm rd}$. Given a unit vector $m\in\R^3$, we denote
by $T_m$ the product of the two great circles perpendicular to $m$.
The diagonal action of $\operatorname{SO}(3)$ gives rise to the
Cheeger deformation $G_t$ of $g_{\rm rd}$. For $t>0$ the planes of
zero curvature of $G_t$ are exactly the tangent planes of the tori
$T_m$. Thus one has a family of flat tori parametrized by
$\mathbb{RP}^2$. We start with the metric $g_\star=\frac32G_{1/2}$.

Fix the standard oriented orthonormal basis $a,b,c$ of $\R^3$.
We will construct a family of metrics
\begin{equation}\label{eq:family}
 g_{\tau,r}=g_\tau+r p_\tau+r^2q_\tau,\qquad
 g_\tau=g_\star+\tau^2h-\tau^3(\rho_a^y)^2+\tau^4 k,
\end{equation}
where $\rho_a^y=(a\times y)\cdot dy$. The tensors $h,k$ are given
in \eqref{eq:hk}, and $p_\tau,q_\tau$ in \eqref{eq:pq}.

\begin{theorem}\label{thm:positive}
There are constants $\epsilon,c_0>0$ such that for $0<\tau<\epsilon$
and $0<|r|\leq c_0\tau^4$ the metric $g_{\tau,r}$ on $M$ has positive
sectional curvature. Moreover,
\begin{equation}\label{eq:min}
 \min_{\pi\in\operatorname{Gr}_2(TM)}\secc_{g_{\tau,r}}(\pi)
     =\frac89 r^2\tau^3+O(r^2\tau^4)
\end{equation}
uniformly in $r$. The metric is polynomial in $\tau,r$ with coefficients
which are rational functions over $\Q$ of $x,y\in\R^3$, regular on $M$.
\end{theorem}

\begin{example}
Taking $r=\tau^{15}$ gives a one-parameter family $\widehat g_\tau$
with minimum sectional curvature $\frac89\tau^{33}+O(\tau^{34})$.
One can also take $r=\tau^5$, in which case the minimum is
$\frac89\tau^{13}+O(\tau^{14})$.
\end{example}

The first deformation in \eqref{eq:family} has the following property.

\begin{theorem}\label{thm:torus}
For $0<|\tau|$ sufficiently small, the metric $g_\tau$ has nonnegative
sectional curvature. The torus $T_c$ is flat and totally geodesic, and
\[
 \secc_{g_\tau}(\pi)=0\quad\Longleftrightarrow\quad
 z\in T_c\ \text{and}\ \pi=T_zT_c,\qquad \pi\subset T_zM.
\]
The Hessian of the sectional curvature on $\operatorname{Gr}_2(TM)$
is positive definite in the six directions normal to this zero set.
\end{theorem}

Burago \cite[Remark 5.2]{Bur} asks for a metric with precisely this
zero-plane property. He also asks whether one can require the metric
to be close to $g_{\rm rd}$. The limit in Theorem~\ref{thm:torus} is
$g_\star$. The first property can also be deduced by stopping the
construction in \cite[Proposition 5.8]{Wul} before the shear, as we
explain in Remark~\ref{rem:other}.

In order to see the problem in passing from Theorem~\ref{thm:torus}
to Theorem~\ref{thm:positive}, let $u,v$ be angular coordinates on
$T_c$. A variation of the induced metric contributes to the first
variation of the curvature by second derivatives of periodic functions.
Their integral over $T_c$ is zero. If we vary the second fundamental
form instead, its contribution to the Gauss equation is quadratic.
At the same order we have to take into account the change of the plane
and of its base point. In particular, the cost of varying the supporting
great circle tends to zero with $\tau$.

We denote by $Jf$ the first variation of the second fundamental form
under a normal displacement $f$ of $T_c$. Let $f$ be the restriction of
an infinitesimal rotation. Although $uf$ is only locally defined, the
commutator
\[
 [J,u]f=J(uf)-uJf
\]
is a well-defined tensor on $T_c$. We prescribe the first variation
under $p_\tau$ to be $[J,u]f+\tau^2W$. The two equations
\eqref{eq:paired} for $W$ occur in different parts of the curvature
calculation. One controls the derivatives in the two directions of
the supporting circle, and the other controls the value at the
displaced plane. Both equations have the same elementary solution
\eqref{eq:W}. The negative square in \eqref{eq:family} then contributes
the positive term in \eqref{eq:min}.

\subsection*{Related work}
For the Cheeger deformation and the description of its flat planes,
see \cite{Che}, \cite[p.~6]{Zil} and \cite{Bet}. Brendle and Hung
\cite[\S\S 2--6]{BH} minimize in the directions transverse to the
zero planes, single out an equatorial torus and use a solution of a
Poisson equation on it to make the cubic coefficient of the reduced
curvature numerator constant. Deng, Hu and Li
\cite[Theorem 1.1 and \S 6]{DHL} give a rational polynomial family
and compute its minimum curvature to leading order. They construct
the cubic term of the metric by means of seven rotations.

The local use of an affine function times a rotation field occurs in
\cite[Lemma 9]{CGS}. In particular the plane we use in
\eqref{eq:plane} at a point of $T_c$ agrees, up to the choice of
axis, with the plane in \cite[(6.3)]{LP}. Li and Petersen shear the
metric by a bundle map and compute the curvature by rotating a squared
length. See also Wulle \cite[\S 5]{Wul}. In our construction $p_\tau$
vanishes as a tensor at every point of $T_c$. We use its first normal
derivatives to realize the commutator and the correction $W$.
Fang and Wu \cite[\S 3]{FW} use a negative square of a rotation
covector and an anisotropic metric on the group to obtain a second
variation estimate for both signs of their deformation parameter.
For metrics converging to the round product see
\cite[Theorem II.1.1]{BQ}.

In Section~\ref{sec:flat} we describe the flat planes and prove
positivity of the transverse Hessian. Section~\ref{sec:first} gives
the proof of Theorem~\ref{thm:torus}. In Sections~\ref{sec:normal}
and \ref{sec:commutator} we study the variation of $T_c$ and in
Section~\ref{sec:positive} we prove Theorem~\ref{thm:positive}.
Finally we measure a circle in a flat torus. For fixed $\alpha>0$,
$t\geq0$, $t\ne1/2$, this separates the metrics \eqref{eq:family}
near $g_\star$ from a neighborhood of $\alpha G_t$ up to homothety
(Proposition~\ref{prop:limit} in Section~\ref{sec:comparison}).

\subsection*{Formalization}
We have formalized Theorems~\ref{thm:positive} and~\ref{thm:torus}
in Lean~4.37.1 with Mathlib. The formal proof gives strict positivity
and the uniform estimate \eqref{eq:min} for both signs of $r$. For
$r=0$ and $0<|\tau|$ sufficiently small, it identifies the zero planes
and shows that the two longitude directions span the kernel of the
curvature Hessian there. The proofs and instructions for checking
them are available on \href{https://github.com/andyzengmath/math-research-lean-formalization/tree/74dfe6ed08944fcfc73b25f3acf00fd4ef161d3b/s2xs2-positive-curvature}{GitHub (revision~74dfe6e)}.

\section{The flat tori}\label{sec:flat}

Throughout this paper $X=\operatorname{Gr}_2(TM)$ is the Grassmann
bundle of unoriented two-planes. We use the conventions
\[
 R(U,V)=[\nabla_U,\nabla_V]-\nabla_{[U,V]},\qquad
 F_g(\pi)=2\secc_g(\pi)
 =\frac{2g(R(U,V)V,U)}{\abs{U\wedge V}_g^2},
\]
where $U,V$ span $\pi$. By the coefficient of a power of a parameter
we mean the ordinary Taylor coefficient.

\subsection{The Cheeger metric}
At $(x,y)\in M$ let $A:\R^3\longrightarrow T_{(x,y)}M$ be given by
$Aq=(q\times x,q\times y)$. Let $A^*$ be its adjoint with respect
to the Euclidean metric and $g_{\rm rd}$. Using the latter to identify
vectors and covectors, we have
\begin{equation}\label{eq:star}
 G_t^{-1}=g_{\rm rd}^{-1}+tAA^*,\qquad
 g_\star^{-1}=\frac23g_{\rm rd}^{-1}+\frac13AA^* .
\end{equation}
In fact for $t>0$ the map
\[
 M\times\operatorname{SO}(3)\longrightarrow M,\qquad
 (x,y,R)\longmapsto(Rx,Ry)
\]
is a Riemannian submersion onto $(M,G_t)$ when the rotation vectors
are given the bi-invariant metric $t^{-1}I$ and $M$ upstairs has the
round product metric. The action on the fibers is isometric, and
pulling back covectors at $R=I$ gives \eqref{eq:star}.

We denote by $Z_m\subset X$ the set of tangent planes of $T_m$, and
put $Z=\bigcup_{[m]\in\mathbb{RP}^2} Z_m$.

\begin{prop}\label{prop:zeros}
For $t>0$, $F_{G_t}\geq 0$ and $F_{G_t}^{-1}(0)=Z$. The submanifold
$Z$ is smooth of codimension four, and the kernel of the Hessian of
$F_{G_t}$ at a point of $Z$ is precisely the tangent space of $Z$.
\end{prop}

\begin{proof}
At $R=I$ a horizontal vector with sphere components $w=(P,Q)$ has
rotation component $\omega=tA^*w=t(x\times P+y\times Q)$. Its
projection is $(I+tAA^*)w$. This is an invertible change of variables
in each Grassmannian. By the submersion formula \cite{ON}, the curvature
numerator downstairs is the sum of
\begin{equation}\label{eq:areas}
 |P_1\wedge P_2|^2+|Q_1\wedge Q_2|^2
       +\frac1{4t}|\omega_1\times\omega_2|^2
\end{equation}
and three quarters of the squared length of the vertical bracket
of basic extensions. Here the last summand of \eqref{eq:areas} follows
from $\nabla_U V=[U,V]/2$ on left invariant fields.

If the curvature is zero, both projections of the plane of the
$w$'s have rank at most one. Their ranks add up to at least two.
Consequently the plane is spanned by $(P,0),(0,Q)$ for some nonzero
$P,Q$. The last summand of \eqref{eq:areas} vanishes if and only if
$x\times P$ and $y\times Q$ determine the same line $[m]$. The
plane is then tangent to $T_m$, and $I+tAA^*$ preserves it.

Conversely the simultaneous reflection in $m^\perp$ is an isometry
of $G_t$, with fixed point set $T_m$. Thus $T_m$ is totally geodesic.
Use angles $u,v$ on its factors with a common origin and positive
orientation about $m$. Both $U=\del_u=(m\times x,0)$ and
$V=\del_v=(0,m\times y)$ have image $m$ under $A^*$. Inverting the
tangent block of the cometric gives the induced metric
\begin{equation}\label{eq:gamma-t}
 \gamma_t=\frac1{1+2t}
 \begin{pmatrix}1+t&-t\\-t&1+t\end{pmatrix}.
\end{equation}
The induced metric is flat. This proves the assertion on the zero set.

It remains to check the rank, in particular at $x=\pm y$. In the
horizontal variables the two oriented sphere areas have independent
differentials at a split plane. Indeed, one can move each generator
in the perpendicular line of the other factor. Their common zero set
consists locally of the split planes. On this set the two maps taking
a point and a tangent line to the axis of the corresponding great
circle are submersions onto $\mathbb{RP}^2$, by rotation equivariance.
The two flags can be varied independently. Equality of the axes imposes
two further conditions, detected to first order by the cross product
in \eqref{eq:areas}. Thus we have a smooth zero set of codimension
four, also over the diagonal and antidiagonal. After division by squared
area, the sum of squares in \eqref{eq:areas} bounds the Hessian from
below by a positive form transverse to $Z$. The differential vanishes
on $Z$, so the Hessian kills every tangent vector to $Z$.
\end{proof}

We will use the following matrices for $g_\star$. Put $C=x\cdot y$.
In the tangent frame $U,V$ and the normal frame $(m,0),(0,m)$ the
two blocks are orthogonal. We denote the tangent metric by $\gamma$
and the normal metric by $B$. By \eqref{eq:star},
\begin{equation}\label{eq:gamma}
 \gamma=\frac18\begin{pmatrix}9&-3\\-3&9\end{pmatrix},\qquad
 B^{-1}=\begin{pmatrix}1&C/3\\ C/3&1\end{pmatrix},\qquad
 \kappa=\frac{2}{\det\gamma}=\frac{16}{9}.
\end{equation}

\subsection{Minimization in the normal directions}
Let us recall an elementary consequence of the implicit function
theorem. Suppose $F_\tau$ is a smooth family on a compact manifold,
$F_0\geq0$, and its zero set $Z$ is a smooth submanifold with positive
normal Hessian. Choose a tubular neighborhood with coordinates
$(z,w)$, where $w$ belongs to a vector bundle over $Z$. We can use
any smooth complement of $TZ$ as the vertical space along $Z$.

\begin{lem}\label{lem:reduce}
On a smaller fixed tube and for $|\tau|$ sufficiently small, there
is a smooth section $w_\tau$ with $w_0=0$ such that
\begin{equation}\label{eq:convex}
 F_\tau(z,w)\geq F_\tau(z,w_\tau(z))+b_0|w-w_\tau(z)|^2
\end{equation}
for some $b_0>0$. Suppose
\[
 F_\tau=F_0+\tau^2F_2+\tau^3F_3+\tau^4F_4+O(\tau^5),\qquad
 F_2|_Z=F_3|_Z=0 .
\]
Then $w_\tau=O(\tau^2)$ and
\begin{equation}\label{eq:reduce}
 F_\tau(z,w_\tau(z))=\tau^4
 \left(F_4(z,0)-\tfrac12 l^t H^{-1}l\right)+O(\tau^5),
 \quad H=\del_w^2 F_0(z,0),\quad l=\del_w F_2(z,0).
\end{equation}
The coefficient in parentheses is independent of the complement.
\end{lem}

\begin{proof}
By compactness the fiber Hessian has a uniform positive lower bound
on a sufficiently small closed tube for all small $|\tau|$. The
implicit function theorem applied to $\del_w F_\tau=0$ gives the
section. Strict convexity implies uniqueness and Taylor's formula gives
\eqref{eq:convex}. Expanding the critical point equation gives
$w_\tau=-\tau^2H^{-1}l+O(\tau^3)$, which implies \eqref{eq:reduce}.
The Hessian of $F_0$ and the differential of $F_2$ annihilate the
tangent space of $Z$, so the minimization takes place on the quotient
by that space. This proves the last assertion.
\end{proof}

All these Taylor estimates hold in any fixed finite number of base
derivatives, by the integral remainder formula on compact sets.
Outside the tube $F_\tau$ is bounded below by a positive constant for
$|\tau|$ small.

\section{The first deformation}\label{sec:first}

In this section we construct a metric for which only one of the
tori $T_m$ contributes planes of zero curvature. We use the convention
$\alpha\odot\beta=\alpha\otimes\beta+\beta\otimes\alpha$ and
$\alpha^2=\alpha\otimes\alpha$. For $p\in\R^3$ put
\[
 \nu_x=(x\times y)\cdot dx,\quad \nu_y=(x\times y)\cdot dy,\quad
 \rho_p^x=(p\times x)\cdot dx,\quad \rho_p^y=(p\times y)\cdot dy .
\]
Let $\iota(x,y)=(x,-y)$. Using $C=x\cdot y$, define
\begin{equation}\label{eq:hk}
\begin{aligned}
 h_p={}&(1+C)(\nu_x-\nu_y)\odot(\rho_p^x-\rho_p^y)
              -\nu_x\odot\rho_p^y-\nu_y\odot\rho_p^x,\\
 \psi(C)={}&\tfrac14(C^4-7C^2-11C),\qquad
 k_p=2\psi(C)\rho_p^x\odot\rho_p^y,\\
 h={}&h_a+\iota^*h_b,\qquad k=k_a+\iota^*k_b .
\end{aligned}
\end{equation}
Recall that $g_\tau=g_\star+\tau^2 h-\tau^3(\rho_a^y)^2+\tau^4 k$.
For $|\tau|$ small this defines a metric by compactness.

On $T_m$ let $\mu=a\cdot m$, $\nu=b\cdot m$, $C=\cos(v-u)$ and
$S=\sin(v-u)$. Both $\nu_x$ and $\nu_y$ vanish on tangent vectors to
$T_m$, and $\rho_p^x,\rho_p^y$ restrict to $(p\cdot m)du,(p\cdot m)dv$,
respectively. In particular
\begin{equation}\label{eq:restriction}
 g_\tau|_{T_m}=\gamma-\tau^3\mu^2dv^2
          +2\tau^4\{\mu^2\psi(C)+\nu^2\psi(-C)\}\,du\odot dv.
\end{equation}
The torus $T_c$ is fixed by simultaneous reflection in $c^\perp$.
This reflection preserves $g_\tau$, since the two cross product
signs in each summand cancel. Thus $T_c$ is totally geodesic with
metric $\gamma$. At $Z_c$ the reflection reverses the two normal
coordinates of the base point and the four graph coordinates of the
plane. It follows that
\begin{equation}\label{eq:critical}
 F_{g_\tau}=0,\qquad dF_{g_\tau}=0\quad\text{on }Z_c .
\end{equation}

\subsection{The reduced curvature}
We use the tube of Lemma~\ref{lem:reduce} along the whole of $Z$ and
write $F_\tau^{\rm red}(z)=F_{g_\tau}(z,w_\tau(z))$. The induced
metric in \eqref{eq:restriction} is constant in the angles through
degree three in $\tau$, and the second fundamental form is $O(\tau^2)$.
The Gauss equation implies that the coefficients of $\tau^2$ and
$\tau^3$ in $F_{g_\tau}$ vanish on $Z$. Hence the cubic term in the
metric does not enter the coefficient of $\tau^4$ in
\eqref{eq:reduce}. To compute this coefficient we can use
$g_\star+\sigma h+\sigma^2 k$ and minimize the quadratic expression
in $\sigma$ and the displacement of the plane.

\begin{prop}\label{prop:profile}
On $Z_m$ one has
\begin{equation}\label{eq:profile}
 F_\tau^{\rm red}
 =\tau^4\{\mu^2 j(C)+\nu^2 j(-C)\}+O(\tau^5),\qquad
 j(C)=\frac{P(C)}{216(6-C)},
\end{equation}
where
\begin{equation}\label{eq:polynomial}
\begin{aligned}
 P(C)={}&1935+5573C+7354C^2-6326C^3\\
        &-16721C^4-307C^5+8712C^6+100C^7 .
\end{aligned}
\end{equation}
In particular $j(C)\geq 8/63$ for $-1\leq C\leq1$.
\end{prop}

\begin{proof}
Let us first assume that $x\ne\pm y$. Then $[m]=[x\times y]$ is
determined smoothly by the point. Thus the Grassmannian at this
point is transverse to $Z$ and can be used for the calculation in
Lemma~\ref{lem:reduce}. Choose $m$ so that $S>0$.

We recall two facts about the linear and constant terms in this
calculation. We use normal covectors for the second fundamental form,
pairing it with the two coordinate vectors in the normal directions.
If a tensor $p$ has zero tangential restriction on $T_m$, the first
variation $H$ of this form under $g_\star+\sigma p$ is
\begin{equation}\label{eq:shape}
 2H_{ij,\alpha}=\del_i p_{j\alpha}+\del_j p_{i\alpha}
                         -\del_\alpha p_{ij}.
\end{equation}
Here $i,j$ are angular indices and $\alpha$ is a signed latitude
index. The formula follows from the Christoffel symbols of the first
kind since $\nabla_i\del_j=0$ along $T_m$. The Gauss equation
expresses the quadratic term at the fixed plane in terms of $H$
and the induced metric. The Codazzi equation expresses the term
linear in $\sigma$ and linear in the slope of the plane in terms of
the normal covariant derivative of $H$. In particular, if $p=h_l$
with $l\perp m$, both contributions from $p$ vanish, since the
reflection in $m^\perp$ preserves $g_\star+\sigma h_l$ and fixes
$T_m$. The same argument applies to $\iota^*h_l$. By linearity
the two first variations of the second fundamental form for $h$
come from $\mu h_m$ and $\nu\iota^*h_m$.

\smallskip
\noindent{\it The two pairs of slopes.}
Put
\[
 D=-U+V,\qquad E=U+V,\qquad d=(m,-m),\qquad e=(m,m).
\]
Consider the involution which interchanges the factors and reflects
both vectors in the plane spanned by $x+y$ and $m$. It fixes $(x,y)$
and sends $(D,E,d,e)$ to $(D,-E,-d,e)$. It preserves $g_\star$.
Interchange negates $h_m$ and preserves $\iota^*h_m$, since
simultaneous antipodal change negates $h_m$. The reflection fixes the
label $m$ and preserves both tensors.

Consequently the quadratic form in the slopes splits into two
orthogonal blocks. The linear term from $h_m$ is supported on the
odd block, with planes spanned by $D+\alpha d,E+\beta e$.
The linear term from $\iota^*h_m$ is supported on the other block.
The mixed term in the quadratic variation at the fixed plane
vanishes by the same symmetry. Since $\iota$ preserves $g_\star$
and changes $C$ to $-C$, it suffices to compute the odd block for
$h_m,k_m$. We first compute the curvature numerator
$\langle R(D+\alpha d,E+\beta e)(E+\beta e),D+\alpha d\rangle$.

\smallskip
\noindent{\it The quadratic term in the slopes.}
Write $v-u=2\theta$, $0<\theta<\pi/2$. Choose an oriented orthonormal
frame $i,j_0,m$ in which
\[
 x=\cos\theta\,i-\sin\theta\,j_0,\qquad
 y=\cos\theta\,i+\sin\theta\,j_0 .
\]
Rotating this pair gives local coordinates $(\theta,R)$ with
$R\in\operatorname{SO}(3)$. Let $X_1,X_2,X_3$ be the left invariant
fields corresponding to $i,j_0,m$, so $[X_1,X_2]=X_3$ cyclically.
At the chosen pair,
\[
 \del_\theta=D,\quad X_1=-\sin\theta\,d,\quad
 X_2=-\cos\theta\,e,\quad X_3=E .
\]
By \eqref{eq:gamma} and rotation invariance the metric is diagonal in
the frame $\del_\theta,X_1,X_2,X_3$, with entries $3,A_1,A_2,A_3$,
where
\[
 A_1=\frac{3(1-C)}{3-C},\qquad A_2=\frac{3(1+C)}{3+C},\qquad
 A_3=\frac32 .
\]
Write $a_i=\sqrt{A_i}$ and $\chi=(A_1+A_2-A_3)/2
=9S^2/(4(9-C^2))$. A prime in this calculation denotes $\del_\theta$.
The Koszul formula gives
\[
 \nabla_D X_i=\frac{a_i'}{a_i}X_i,\quad
 \nabla_{X_3}X_1=\frac{\chi}{A_2}X_2,\quad
 \nabla_{X_3}X_2=-\frac{\chi}{A_1}X_1,\quad
 \nabla_{X_3}X_3=0 .
\]
In particular the normal connection of $T_m$ is given by
\begin{equation}\label{eq:normal}
\begin{aligned}
 \nabla_D^\perp d&=-\frac S{3-C}d,&
 \nabla_D^\perp e&=\frac S{3+C}e,\\
 \nabla_E^\perp d&=\frac{3S}{4(3-C)}e,&
 \nabla_E^\perp e&=-\frac{3S}{4(3+C)}d .
\end{aligned}
\end{equation}

Let $Q$ be the matrix of the quadratic term in $(\alpha,\beta)$.
Using $\nabla_{X_i}X_3=\nabla_{X_3}X_i+[X_i,X_3]$ we obtain
\[
\begin{aligned}
 Q_{11}&=\frac{A_3-A_2+\chi^2/A_2}{\sin^2\theta},\qquad
 Q_{22}=-\frac{a_2 a_2''}{\cos^2\theta},\\
 Q_{12}&=\langle R(D,E)e,d\rangle+\langle R(D,e)E,d\rangle\\
       &=\frac{A_1'/2-2\chi'+\chi(2a_1'/a_1+a_2'/a_2)}
                 {\sin\theta\cos\theta}.
\end{aligned}
\]
For example, the two summands in $Q_{12}$, after multiplication by
$\sin\theta\cos\theta$, are $-\chi'+\chi(a_1'/a_1+a_2'/a_2)$ and
$A_1'/2-\chi'+\chi a_1'/a_1$. Since $C'=-2S$, we get
\begin{equation}\label{eq:Q}
\begin{aligned}
 Q_{11}&=\frac{3(81-48C-C^2)}{8(3+C)(3-C)^2},&
 Q_{22}&=\frac{24(3-C)}{(3+C)^3},\\
 Q_{12}&=\frac{3(15-7C)}{(3-C)(3+C)^2},&
 \det Q&=\frac{9(1-C)(6-C)}{(3-C)^2(3+C)^3}.
\end{aligned}
\end{equation}

\smallskip
\noindent{\it The terms from the two tensors.}
Let $D_1$ denote the form in \eqref{eq:shape} for $p=h_m$. In
the order $uu,uv,vv$ its three columns are
\begin{equation}\label{eq:D1}
 X_0=\binom{1-2C-3C^2}{3C+2C^2},\quad
 Y_0=\frac{C(6+5C)}2\binom{1}{-1},\quad
 Z_0=-\binom{3C+2C^2}{1-2C-3C^2}.
\end{equation}
Indeed the two mixed rows of $h_m$ at the torus are
$S(1+C,-2-C)$ and $S(-2-C,1+C)$. To first order in the two
latitudes $s,t$, the components $uu,vv,uv$ are respectively
\[
 2(1+C)(Cs-t),\qquad 2(1+C)(s-Ct),\qquad
 -(2+C)(1+C)(s-t).
\]
Substitution in \eqref{eq:shape} gives \eqref{eq:D1}. Changing the
tangent frame to $D,E$ we have
\[
 (D_1)_{DD}=n\binom{1}{-1},\qquad
 (D_1)_{DE}=l\binom{1}{1},\qquad
 (D_1)_{EE}=k_0\binom{1}{-1},
\]
where $n=1-11C-10C^2$, $l=C^2-C-1$ and $k_0=1+C$.

Write the mixed term of the numerator as
$\sigma(\ell_1\alpha+\ell_2\beta)$. The slope derivative replaces one
of the two bivectors at a time. The two terms agree, so by Codazzi
\[
\begin{aligned}
 \ell_1&=2(\nabla_D^\vee (D_1)_{EE}-\nabla_E^\vee (D_1)_{DE})(d),\\
 \ell_2&=-2(\nabla_D^\vee (D_1)_{DE}-\nabla_E^\vee (D_1)_{DD})(e),
\end{aligned}
\]
where $\nabla^\vee$ denotes the dual normal connection.
By \eqref{eq:normal},
\begin{equation}\label{eq:ell}
\begin{aligned}
 \ell_1&=4\left(k_0'+\frac{S(k_0+3l/4)}{3-C}\right)
          =\frac{S(-23+9C+3C^2)}{3-C},\\
 \ell_2&=-4\left(l'-\frac{S(l+3n/4)}{3+C}\right)
          =-\frac{S(25-3C+10C^2)}{3+C}.
\end{aligned}
\end{equation}
Finally the coefficient of $\sigma^2$ at the fixed plane is
\[
\begin{aligned}
 T_0&=-2\frac{d^2}{d\theta^2}\psi(\cos 2\theta)
          +2(1+C/3)l^2-2(1-C/3)n k_0\\
    &=\tfrac13(2C^5+78C^4+4C^3-136C^2+10C+84).
\end{aligned}
\]
Here the first term is the linearized intrinsic curvature numerator
$-\del_D^2 k_m(E,E)/2$, since $k_m(E,E)=4\psi(C)$ and the coefficients
are constant in the $E$ direction. The other two terms follow from
the Gauss equation applied with the cometric $B^{-1}$ in
\eqref{eq:gamma}.

\smallskip
\noindent{\it The minimum.}
Completing the square in the slopes gives the reduced coefficient of
the numerator. Substituting \eqref{eq:Q} and \eqref{eq:ell} gives
\begin{equation}\label{eq:adjugate}
 T_0-\frac{Q_{22}\ell_1^2-2Q_{12}\ell_1\ell_2+Q_{11}\ell_2^2}
                 {4\det Q}
        =\frac{P(C)}{96(6-C)} .
\end{equation}
The constant and linear terms of the numerator vanish. Thus to pass
to $F_g$ we multiply this coefficient by
$2/|D\wedge E|_{g_\star}^2=4/9$. Restoring the two labels gives
\eqref{eq:profile}. Although $\det Q$ tends to zero at $C=1$, the
reduced coefficient in Lemma~\ref{lem:reduce} is smooth on all of
$Z$ by Proposition~\ref{prop:zeros}. The formula extends to both
$C=1$ and $C=-1$ by continuity.

To see how to choose the quartic in \eqref{eq:hk}, observe that
$\psi$ enters the left hand side of \eqref{eq:adjugate} only through
\[
 -2\frac{d^2}{d\theta^2}\psi(\cos 2\theta)
   =-8\big((1-C^2)\psi''(C)-C\psi'(C)\big),
\]
where the primes on the right denote derivatives in $C$. Thus the
coefficients of $P$ depend affinely on those of the quartic. To
obtain the lower bound on $j$ it suffices to impose linear
inequalities on the Bernstein coefficients of $P$ on the two
halves of the interval. Write $p_i$ for the coefficient of $C^i$
in \eqref{eq:polynomial}. For $0\leq z\leq1$ we have
\[
 105P(\pm z)=\sum_{k=0}^7 b_k^\pm\binom7k z^k(1-z)^{7-k},\qquad
 b_k^\pm=105\sum_{i=0}^k(\pm1)^i p_i\frac{\binom ki}{\binom7i}.
\]
The two rows of coefficients, in increasing order of $k$, are
\[
\begin{array}{c|rrrrrrrr}
 +&203175&286770&407135&545292&632100&546720&245760&33600\\
 -&203175&119580&72755&81678&115164&93400&20160&235200 .
\end{array}
\]
The basis functions are nonnegative and sum to one. Hence
$P(C)\geq20160/105=192$, which gives $j(C)\geq192/(216\cdot7)=8/63$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torus}]
Near $[c]$ choose the representative of the axis
\[
 m=\mu a+\nu b+\sqrt{1-|\eta|^2}\,c,\qquad \eta=(\mu,\nu).
\]
Rotate the angular frame smoothly with $m$, so $C=\cos(v-u)$ is
independent of $\eta$. By \eqref{eq:critical} and the uniqueness of
the fiber minimum, $w_\tau=0$ on $Z_c$. Both the reduced value and
its differential vanish there. The same is true of the leading
coefficient in \eqref{eq:profile}. Thus the $O(\tau^5)$ remainder,
which is $O(\tau^5)$ also in two derivatives, is bounded in absolute
value by a constant times $|\tau|^5|\eta|^2$. This follows by Taylor
expansion in $\eta$ near zero and by compactness elsewhere. The
quantity $|\eta|^2=1-(c\cdot m)^2$ is defined on all of $Z$.

It follows from \eqref{eq:convex} and Proposition~\ref{prop:profile}
that for some $b_1>0$ on a fixed tube around $Z$,
\begin{equation}\label{eq:lower}
 F_{g_\tau}(z,w)\ \geq\
 b_1\big(|w-w_\tau(z)|^2+\tau^4|\eta|^2\big).
\end{equation}
The right hand side vanishes precisely on $Z_c$ for $\tau\ne0$.
In the coordinates $(u,v,\eta,w-w_\tau(z))$ it gives a positive
quadratic lower bound in the last six variables for each such $\tau$.
The complement of the tube has a uniform positive lower bound.
\end{proof}

\begin{rem}\label{rem:other}
For $N=3$ consider Wulle's path $g_0+t\mathcal A+t^2 K$
\cite[Propositions 5.1 and 5.8]{Wul}. The initial normal Hessian
is positive. Since $\mathcal A$ vanishes on tangent pairs on every
$T_m$ \cite[Lemma 5.5]{Wul}, the first coefficient vanishes on $Z$.
The reduced second coefficient in his normalization is at least
$(\mu^2+\nu^2)/48$. The torus $T_c$ stays flat and totally geodesic.
A normal displacement has zero first induced variation, so Gauss
gives criticality on $Z_c$. The preceding Taylor argument applies
to the cubic remainder. For $m_s^\circ$ in
\cite[(4.2), (5.1)--(5.2)]{LP} with $\varepsilon=0$ the analogous
bound for the second coefficient of the reduced $\secc/3$ is
$(\mu^2+\nu^2)/4$, and reflection gives criticality on $Z_c$.
\end{rem}

\section{The normal variation of the torus}\label{sec:normal}

We now work on $T_c$. Take the angles $u,v$ from $a$ towards $b$ and
let $s,t$ be the signed latitudes, so that
\[
 x=\cos s(\cos u\,a+\sin u\,b)+\sin s\,c,\qquad
 y=\cos t(\cos v\,a+\sin v\,b)+\sin t\,c .
\]
Fix $g=g_\tau$. Along $T_c$ the metric has orthogonal blocks
$\gamma,B_\tau$, and $\nabla_i\del_j=0$ for $i,j=u,v$. Put
$B=B_\tau$, $N=B^{-1}$. In the normal frame $\del_s,\del_t$ and
its dual we write vectors and covectors as columns, using $B$ to
lower an index.

Near $Z_c$ we use the six transverse coordinates
$\xi=(z,\xi_u,\xi_v)$, where $z=(s,t)^t$ and the plane is spanned by
\[
 \del_u+\xi_u^s\del_s+\xi_u^t\del_t,\qquad
 \del_v+\xi_v^s\del_s+\xi_v^t\del_t .
\]
We write $\H$ for the Hessian of $F_g$ in these six variables at
$\xi=0$. For a symmetric tensor $k$ on the torus let
\begin{equation}\label{eq:curl}
 \E(k)=\del_v^2 k_{uu}+\del_u^2 k_{vv}-2\del_u\del_v k_{uv}.
\end{equation}
The operator $\E$ acts componentwise and kills symmetrized derivatives.

\subsection{Varying the metric}
Suppose $p$ is a symmetric tensor whose tangential restriction to
$T_c$ is zero. Write $D=(D_{uu},D_{uv},D_{vv})$ for the first
variation of $\II$ under $g+rp$, with the normal index lowered.
Formula \eqref{eq:shape} holds for $g$ as well. Every such array $D$
can be realized by a tensor $p$. For instance in the latitude chart put
\begin{equation}\label{eq:realize}
 p_{ij}=-2\chi(s,t)\,z^tD_{ij},\qquad
 p_{i\alpha}=p_{\alpha\beta}=0,
\end{equation}
where $\chi$ is smooth, equal to one near the origin and supported
inside the latitude chart. Since $du,dv$ are defined on the whole
tube, we may extend $p$ by zero.

We denote by $Jf$ the variation of the same form when we keep the
metric fixed and displace $T_c$ by a normal field $f$. In particular
$Jz_0$ is defined for a constant column $z_0$. Put
\[
 \CG(D)=\kappa\big(D_{uv}^tND_{uv}-D_{uu}^tND_{vv}\big),
\qquad
 \CG(D,D')=\tfrac12\big(\CG(D+D')-\CG(D)-\CG(D')\big).
\]

\begin{lem}\label{lem:variation}
For any symmetric tensor $q$, the Taylor polynomial of degree two
in $(\xi,r)$ of $F_{g+rp+r^2q}$ at $(0,0)$ is
\begin{equation}\label{eq:quadratic}
 \tfrac12\xi^t\H\xi+r\xi^t\CL D+
 r^2\left(\CG(D)-\tfrac{\kappa}{2}\E(q|_{T_c})\right).
\end{equation}
Here $\CL D$ is the transverse differential of the first curvature
variation. Its three blocks are given by
\begin{equation}\label{eq:L}
\begin{aligned}
 z_0^t(\CL D)_{\rm base}
   &=\kappa z_0^t\E(D)+2\CG(D,Jz_0),\\
 (\CL D)_u&=2\kappa(\nabla^\vee_uD_{vv}-\nabla^\vee_vD_{uv}),\\
 (\CL D)_v&=2\kappa(\nabla^\vee_vD_{uu}-\nabla^\vee_uD_{uv}).
\end{aligned}
\end{equation}
\end{lem}

\begin{proof}
At the tangent plane of the fixed torus the Gauss equation gives
\[
 F=2K_{\rm int}+
 \frac{2}{\det(g|_{T_c})}
 \big(\abs{\II_{uv}}^2-\langle\II_{uu},\II_{vv}\rangle\big),
\]
where $K_{\rm int}$ is the intrinsic Gaussian curvature. At the
constant metric $\gamma$, differentiating the first kind Christoffel
symbols gives the variation $-\kappa\E(k)/2$ of $2K_{\rm int}$ for
an induced variation $k$. Since $p|_{T_c}=0$ on tangent pairs, the
first curvature variation vanishes there. The second coefficient at
the fixed plane is the coefficient of $r^2$ in \eqref{eq:quadratic}.

For the base block consider the torus at constant latitude $\delta z_0$
in the metric $g+rp$. The two first variations of the induced metric
vanish separately, by reflection and by the hypothesis on $p$.
The mixed derivative is $z_0^\alpha\del_\alpha p_{ij}$, with summation
over $\alpha$. By \eqref{eq:shape} this is a symmetrized derivative
minus $2z_0^tD_{ij}$. Applying \eqref{eq:curl} and polarizing the
quadratic term of the Gauss equation gives the first line of
\eqref{eq:L}.

For the two slope blocks, differentiating the bivector in the
curvature numerator gives twice the components
\[
 \langle R(\del_u,\del_v)\del_v,\del_\alpha\rangle,\qquad
 -\langle R(\del_u,\del_v)\del_u,\del_\alpha\rangle ,
 \quad \alpha=s,t.
\]
The normal component of $R$ on tangent vectors is the alternating
covariant derivative of $\II$. At $\II=0$ its linearization is the
corresponding derivative of $D$. The change of normal projection
contributes zero since both the all-tangent and one-normal curvature
components vanish at the original plane. The numerator, its first
spatial derivative and its first $r$ derivative vanish there by
\eqref{eq:critical} and the first part of the proof. Thus differentiating
the denominator gives no mixed term. This proves \eqref{eq:L}.
\end{proof}

\subsection{Varying the immersion}
For a normal field $f$ write
$\mathcal C f=(f,\del_u f,\del_v f)$ for the displacement of the
point and plane. In terms of Christoffel symbols of the first kind
$\Gamma_{ij,k}=g(\nabla_i\del_j,\del_k)$ we have
\begin{equation}\label{eq:J}
 (Jf)_{ij}=B\del_i\del_j f+U_i\del_j f+U_j\del_i f+A_{ij}f,
\end{equation}
where $(U_i)_{\alpha\beta}=\Gamma_{i\beta,\alpha}$ and
$(A_{ij})_{\alpha\beta}=\del_\beta\Gamma_{ij,\alpha}$ on $T_c$.
Indeed, differentiate the covariant derivative of the tangent vectors
of the graph $z=\delta f(u,v)$ at $\delta=0$. The variation of the
projection again multiplies $\nabla_i\del_j=0$. Notice that
$B\nabla_i^\perp f=B\del_i f+U_i f$.

\begin{lem}\label{lem:natural}
The operators $J$ and $\CL$ satisfy
\begin{equation}\label{eq:natural}
 \CL Jf=\H\,\mathcal C f .
\end{equation}
\end{lem}

\begin{proof}
Extend the normal field to a vector field near the torus and let
$\phi_\delta$ be its local flow. Pulling back $g$ by $\phi_\delta$
gives the variation $Jf$ of $\II$. The induced metric has zero
first variation by total geodesicity. On the plane bundle
$F_{\phi_\delta^*g}$ is the pullback of $F_g$ by the lifted flow.
Its infinitesimal displacement at $Z_c$ has transverse coordinates
$\mathcal C f$. Taking a spatial differential, the derivative of the
displacement multiplies $dF_g=0$. Lemma~\ref{lem:variation} gives
\eqref{eq:natural}, also for a locally defined $f$.
\end{proof}

\section{The rotation commutator}\label{sec:commutator}

Let $u$ denote a local real lifting of the first angle. For a linear
differential operator $P$ we write $[P,u]f=P(uf)-uP(f)$. Two liftings
differ locally by a constant, so this expression is periodic. For the
operators in Section~\ref{sec:normal}, put
\begin{equation}\label{eq:commutators}
\begin{aligned}
 T&=[J,u]f=(2B\nabla^\perp_u f,B\nabla^\perp_v f,0),\\
 e_f&=[\mathcal C,u]f=(0,f,0),\\
 \CA D&=[\CL,u]D
 =2\kappa(\del_u D_{vv}-\del_v D_{uv},D_{vv},-D_{uv}).
\end{aligned}
\end{equation}
These formulas follow from \eqref{eq:J} and \eqref{eq:L}. In particular
$\CA$ is independent of $\tau$. Applying \eqref{eq:natural} to $uf$
and subtracting $u$ times \eqref{eq:natural} gives
\begin{equation}\label{eq:commute}
 \CL T=\H e_f-\CA Jf .
\end{equation}

For an array $D$ we use the notation
\[
 \Xi_f(D)=\del_u(f^tD_{vv})-\del_v(f^tD_{uv}).
\]
The two pairings with $\CA D$ and $\CL D$ satisfy
\begin{equation}\label{eq:Xi}
 (\mathcal C f)^t\CA D=2\kappa\Xi_f(D),\qquad
 2\CG(T,D)=e_f^t\CL D-2\kappa\Xi_f(D).
\end{equation}
The first follows from the product rule. For the second, write
$2\CG(T,D)$ as
$2\kappa\big((\nabla_v^\perp f)^tD_{uv}
 -(\nabla_u^\perp f)^tD_{vv}\big)$
and apply the product rule for the dual connection.

\begin{prop}\label{prop:translate}
Suppose the first variation of $\II$ under $p$ is $D=T+w$, where
$p$ vanishes on tangent pairs. Write $\zeta=\xi+r e_f$. Then
\eqref{eq:quadratic} is equal to
\begin{equation}\label{eq:translated}
 \tfrac12\zeta^t\H\zeta+r\zeta^t b_*+r^2 I,\qquad
 b_*=\CL w-\CA Jf,
\end{equation}
where
\begin{equation}\label{eq:I}
\begin{aligned}
 I={}&\kappa f^t(Jf)_{vv}-2\kappa\Xi_f(w)+\CG(w)\\
    &+\frac{\kappa}{2}
        \big(\del_v^2(f^tBf)-\E(q|_{T_c})\big).
\end{aligned}
\end{equation}
\end{prop}

\begin{proof}
The linear coefficient in $\zeta$ follows from \eqref{eq:commute}.
The change in the scalar coefficient of $r^2$ is
$-e_f^t\CL D+e_f^t\H e_f/2$. Expand $\CG(T+w)$ and apply
\eqref{eq:Xi} first to $w$, then to $T$. The terms involving $w$
give $\CG(w)-2\kappa\Xi_f(w)$. The remaining terms, apart from the
one involving $q$, give
\[
 \tfrac12 e_f^t\CA Jf-\kappa\Xi_f(T).
\]
Now $e_f^t\CA Jf=2\kappa f^t(Jf)_{vv}$ and $T_{vv}=0$. By metric
compatibility $f^tT_{uv}=\del_v(f^tBf)/2$, which proves \eqref{eq:I}.
\end{proof}

\subsection{The two rotations}
The infinitesimal rotations about $b$ and $-a$ restrict to the normal
fields
\[
 f_1=\binom{-\cos u}{-\cos v},\qquad
 f_2=\binom{-\sin u}{-\sin v}.
\]
They vary $m$ at $c$ in the directions $a,b$, respectively. Thus the
two vectors $\mathcal C f_i$ together with the angular directions
span $TZ$ along $Z_c$, including at $x=\pm y$.

We now take $f=f_1$ and write $L=(b\times x,b\times y)$.
We indicate by a subscript $\tau$ the dependence of the operators
on $g_\tau$. We claim that
\begin{equation}\label{eq:D3}
 J_\tau f=\tau^2D_1+\tau^3D_3+\tau^4D_4,\qquad
 D_3=\left(0,0,\binom{0}{-2\cos v}\right),
\end{equation}
where $D_1$ is given in \eqref{eq:D1} and $D_4$ is a fixed smooth
array. Indeed consider the pullback of $g_\tau$ by the rotation
about $b$. Its derivative is the Lie derivative along $L$. The
pullback rotates the label $a$ in \eqref{eq:hk} by the inverse
rotation, with derivative $c$. It fixes $b$, preserves $g_\star$ and
commutes with $\iota$. Thus the derivative of $h$ is $h_c$ and that
of $-(\rho_a^y)^2$ is $-\rho_a^y\odot\rho_c^y$. In our coordinates
\[
 \rho_a^y=-\cos v\sin t\cos t\,dv+\sin v\,dt,\qquad
 \rho_c^y=\cos^2t\,dv .
\]
At $t=0$ the $vt$ entry of $-\rho_a^y\odot\rho_c^y$ is $-\sin v$
and the $t$ derivative of its $vv$ entry is $2\cos v$. The claim
follows from \eqref{eq:shape}, since this formula for the lowered
variation uses only derivatives of the varying tensor.

\begin{lem}\label{lem:tilts}
At $\tau=0$, for any smooth array $W$ on the torus one has
\begin{equation}\label{eq:tilts}
 (\mathcal C f_i)^t\CL_0 W=\kappa\E(f_i^t W),\qquad i=1,2 .
\end{equation}
Here the pairing on the right is taken in each of the three columns.
\end{lem}

\begin{proof}
Realize $W$ by the tensor in \eqref{eq:realize}. For $g_\star$ the
first curvature variation on every $T_m$ is $-\kappa/2$ times
$\E$ of the tangential restriction of this tensor, by the Gauss
equation. Use the angles transported by the rotation so that
$\gamma$ is fixed. On $T_c$ the entire tensor vanishes. Thus in the
derivative of its restriction only the displacement of the point
contributes. By \eqref{eq:realize} that derivative is $-2 f_i^tW$.
This proves the lemma.
\end{proof}

\subsection{Two equations for one tensor}
We want the coefficient of $\tau^2$ in $b_*$ to vanish on both
vectors $\mathcal C f_i$ and the term of the same order in $I$ to
vanish at every point. In view of \eqref{eq:Xi} and \eqref{eq:tilts},
taking $w=\tau^2W$ leads to the following calculation.

\begin{lem}\label{lem:W}
For $C=\cos(v-u)$ and $S=\sin(v-u)$ put
\begin{equation}\label{eq:W}
 W=\frac{S}{4}
  \left(\binom{-4+5C}{4+4C},\
        \binom{4-4C}{-2C},\
        \binom{4C}{0}\right).
\end{equation}
Then for $i=1,2$,
\begin{equation}\label{eq:paired}
 \E(f_i^tW)=2\Xi_{f_i}(D_1),\qquad
 2\Xi_{f_i}(W)=f_i^t(D_1)_{vv}.
\end{equation}
\end{lem}

\begin{proof}
Write the two entries of $f_i$ as $x_0,y_0$, and put
$p=\del_u x_0$, $q=\del_v y_0$. We have
\begin{equation}\label{eq:angles}
 y_0=Cx_0+Sp,\qquad q=-Sx_0+Cp .
\end{equation}
One can look for each column of $W$ in the form $S(A+CB)$ with
constant columns $A,B$. The equations are then linear in these
columns. We give the substitution for \eqref{eq:W}.
Write $W=(X,Y,Z')$ and use a dot for differentiation in $v-u$.
For example the coefficients of $x_0,p,y_0,q$ in $\E(f_i^tW)$ are
\[
 \ddot X_s+2\ddot Y_s+\ddot Z'_s-Z'_s,\quad
 -2(\dot Y_s+\dot Z'_s),\quad
 \ddot X_t+2\ddot Y_t+\ddot Z'_t-X_t,\quad
 2(\dot X_t+\dot Y_t),
\]
where $s,t$ denote the two components. Using $\dot C=-S$,
$\dot S=C$ and \eqref{eq:D1}, the two left sides of
\eqref{eq:paired} minus the right sides have coefficient matrix
\[
 \begin{pmatrix}
 -S(1+4C)&4C+4C^2&-3CS&-1-4C-3C^2\\
 C+2C^2&2SC&-2C-C^2&SC
 \end{pmatrix}.
\]
Both rows give zero by \eqref{eq:angles} and $C^2+S^2=1$.
\end{proof}

We can now prescribe the two variations along $T_c$. Take
\begin{equation}\label{eq:prescribe}
 D=[J_\tau,u]f+\tau^2 W,\qquad
 q|_{T_c}=(f^tB_\tau f-\tau^3\cos^2 v)\,du^2 .
\end{equation}

\begin{prop}\label{prop:estimates}
For the choice \eqref{eq:prescribe}, uniformly on $Z_c$,
\begin{equation}\label{eq:at-center}
 b_*=O(\tau^2),\qquad
 (\mathcal C f_i)^t b_*=O(\tau^4)\quad(i=1,2),\qquad
 I=\frac{16}{9}\tau^3+O(\tau^4).
\end{equation}
\end{prop}

\begin{proof}
The coefficients of $\CL_\tau$ differ from those of $\CL_0$ by
$O(\tau^2)$ since $g_\tau=g_\star+O(\tau^2)$ smoothly. It follows
from \eqref{eq:translated} and \eqref{eq:D3} that
\[
 b_*=\tau^2(\CL_0W-\CA D_1)-\tau^3\CA D_3+O(\tau^4).
\]
Pairing the second order term with $\mathcal C f_i$ gives zero by
\eqref{eq:Xi}, \eqref{eq:tilts} and the first equation in
\eqref{eq:paired}. The cubic term also pairs to zero since
$\Xi_{f_i}(D_3)=0$. Indeed the only nonzero component of $D_3$ is
the second entry in the $vv$ column and its pairing depends only on
$v$.

In \eqref{eq:I} the term $\CG(\tau^2W)$ is $O(\tau^4)$. The term
of degree two cancels by the second equation of \eqref{eq:paired}
with $i=1$. Since $f^t(D_3)_{vv}=2\cos^2 v$, the term of degree
three is
\[
 \kappa\tau^3\left(2\cos^2 v+
                 \tfrac12\del_v^2(\cos^2 v)\right)=\kappa\tau^3 .
\]
Now apply \eqref{eq:gamma}.
\end{proof}

\section{Positive sectional curvature}\label{sec:positive}

\subsection{The metric on the product}
It remains to realize \eqref{eq:prescribe} on $M$ and prove the
curvature estimate on the whole plane bundle. Put
\[
\begin{aligned}
 E_u&=(c\times x,0),& E_v&=(0,c\times y),\\
 N_s&=(c-(c\cdot x)x,0),&N_t&=(0,c-(c\cdot y)y),\\
 z_s&=c\cdot x,&z_t&=c\cdot y,\qquad
 \lambda_u=\rho_c^x,\quad\lambda_v=\rho_c^y .
\end{aligned}
\]
Recall that $L=(b\times x,b\times y)$. Define two columns $P_u,P_v$
on $M$ by
\begin{equation}\label{eq:P}
 (P_i)_\alpha=g_\tau(\nabla^{g_\tau}_{E_i}L,N_\alpha),\qquad
 i=u,v,\quad\alpha=s,t .
\end{equation}
Let $\widetilde W$ be given by \eqref{eq:W} with $C=x\cdot y$ and
$S=c\cdot(x\times y)$. We set
\begin{equation}\label{eq:pq}
\begin{aligned}
 \widetilde D&=(2P_u,P_v,0)+\tau^2\widetilde W,\\
 p_\tau&=-2\sum_{i,j,\alpha}z_\alpha
                   \widetilde D_{ij,\alpha}\,\lambda_i\otimes\lambda_j,\\
 q_\tau&=\big(g_\tau(L,L)-\tau^3(a\cdot y)^2\big)\lambda_u^2 .
\end{aligned}
\end{equation}
In the sum $i,j$ run independently over $u,v$ and
$\widetilde D_{vu}=\widetilde D_{uv}$. These are global tensors,
including at the poles of either sphere.

\begin{lem}\label{lem:realize}
The tensors $p_\tau,q_\tau$ satisfy \eqref{eq:prescribe}. The family
$g_{\tau,r}$ in \eqref{eq:family} is a Riemannian metric for
$|\tau|,|r|$ sufficiently small and has the rationality property in
Theorem~\ref{thm:positive}.
\end{lem}

\begin{proof}
On $T_c$, $E_u,E_v,N_s,N_t$ are the coordinate vectors and $L$
restricts to $f$. Thus $P_i=B_\tau\nabla_i^\perp f$. Moreover,
$\lambda_u,\lambda_v$ restrict to $du,dv$ and $(z_s,z_t)=(\sin s,\sin t)$
in the chart of Section~\ref{sec:normal}. The tensor $p_\tau$ vanishes
on all pairs along $T_c$ and
$\del_\alpha(p_\tau)_{ij}=-2\widetilde D_{ij,\alpha}$ there.
Equations \eqref{eq:shape} and \eqref{eq:commutators} now give the
first formula of \eqref{eq:prescribe}. The second follows from
$a\cdot y=\cos v$ on the torus.

In ambient coordinates $g_\star$ is the restriction of
$3(2I_6+AA^t)^{-1}$. This matrix preserves the tangent space and
its Euclidean orthogonal complement and has a strictly positive
denominator. All the remaining coefficients in $g_\tau$ are
polynomial in $x,y$. By the Koszul formula the right side of
\eqref{eq:P} is linear in $g_\tau$ and its first derivatives.
It uses only contractions, derivatives along polynomial tangent
fields and Lie brackets of such fields. Thus it is polynomial in
$\tau$ with rational coefficients in the ambient coordinates,
regular on $M$. The same conclusion follows for \eqref{eq:pq}
and \eqref{eq:family}, with both parameters allowed. Positive
definiteness in a common neighborhood of $(0,0)$ follows from
compactness.
\end{proof}

\subsection{The minimum over all planes}
In order to estimate the curvature on all planes at once, we change
variables in the Grassmann bundle. Let
\begin{equation}\label{eq:plane}
 \Phi_r(\pi)=(\id-rL\otimes\lambda_u)\pi,\qquad
 F_{\tau,r}^\sharp=F_{g_{\tau,r}}\circ\Phi_r .
\end{equation}
For small $|r|$ this is a diffeomorphism of $X$. At a point of
$T_c$ the image of its tangent plane is
$\Span\{\del_u-rL,\del_v\}$. Let $R_\alpha$ be rotation about $b$.
If the point has angles $u_0,v_0$, the surface
\[
 (u,v)\longmapsto R_{-r(u-u_0)}(x(u),y(v))
\]
passes through that point with the indicated tangent plane. This
is the centered longitude calculation of \cite[(6.2)--(6.3)]{LP}.

Expand with respect to $r$ on the compact plane bundle,
\begin{equation}\label{eq:expand-r}
 F_{\tau,r}^\sharp=F_{g_\tau}+rF_\tau^{(1)}+r^2F_\tau^{(2)}+O(|r|^3).
\end{equation}
The remainder is uniform up to $\tau=0$. At a point of $Z_c$ the
linear part of the change in the transverse coordinates is
$\xi\mapsto\xi-r e_f$. Since the constant and linear terms in
\eqref{eq:quadratic} vanish, this linear part suffices to transform
the entire quadratic polynomial. Proposition~\ref{prop:translate}
then gives
\begin{equation}\label{eq:sharp}
 F_\tau^{(1)}=0,\qquad \del_\xi F_\tau^{(1)}=b_*,
 \qquad F_\tau^{(2)}=I\quad\text{on }Z_c .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
In a fixed neighborhood of $Z_c$ use the coordinates
$(u,v,\eta,\omega)$ of \eqref{eq:lower}, where
$\omega=w-w_\tau(z)$ and $z\in Z$ has coordinates $(u,v,\eta)$.
All comparisons below are uniform on finitely many compact coordinate
neighborhoods. At $\eta=\omega=0$, \eqref{eq:sharp} and
Proposition~\ref{prop:estimates} show that the differential of
$F_\tau^{(1)}$ is $O(\tau^2)$ in all directions and $O(\tau^4)$
on $TZ$. Indeed it vanishes in the angular directions, and the
remaining two directions of $TZ$ are the rotations $f_1,f_2$.
When we differentiate in $\eta$ at fixed $\omega=0$ we also
differentiate $w_\tau(z)$. The additional term is
$O(\tau^2)O(\tau^2)=O(\tau^4)$ by Lemma~\ref{lem:reduce}.

Consequently, for some constant $A>0$, Taylor's formula gives
\begin{equation}\label{eq:bounds}
\begin{aligned}
 |F_\tau^{(1)}|&\leq
  A\big(\tau^2|\omega|+\tau^4|\eta|+|\omega|^2+|\eta|^2\big),\\
 |F_\tau^{(2)}-\kappa\tau^3|&\leq
  A\big(\tau^4+|\omega|+|\eta|\big).
\end{aligned}
\end{equation}
Here the second spatial derivatives of $F_\tau^{(1)}$ and the first
spatial derivatives of $F_\tau^{(2)}$ are bounded, since both the
metric and the change of variables are smooth at the origin in
parameter space.

Take $0<\tau<1$ sufficiently small and $|r|\leq c_0\tau^4$. Choose
$c_0>0$ so that the terms $A|r|(|\omega|^2+|\eta|^2)$ are bounded
by one quarter of the right hand side of \eqref{eq:lower}.
To deal with the linear terms in \eqref{eq:bounds}, use
$2xy\leq\delta x^2+\delta^{-1}y^2$ with $x=|\omega|$ and
$x=\tau^2|\eta|$, respectively. The resulting errors are bounded
by a constant times
\[
 (|r|\tau^2+r^2)^2+\tau^{-4}(|r|\tau^4+r^2)^2
   \ \leq\ 4\big(r^2\tau^4+r^4/\tau^4\big).
\]
Taking $\delta$ sufficiently small in terms of $b_1$ and $A$ we
obtain from \eqref{eq:lower} and \eqref{eq:expand-r}
\begin{equation}\label{eq:final-bound}
\begin{aligned}
 F_{\tau,r}^\sharp\ \geq\ &
 b_2\big(|\omega|^2+\tau^4|\eta|^2\big)+\kappa r^2\tau^3\\
 &-A_1\big(r^2\tau^4+r^4/\tau^4+|r|^3\big)
\end{aligned}
\end{equation}
for some $b_2,A_1>0$. Since $|r|\leq c_0\tau^4$, the last line is
$O(r^2\tau^4)$ uniformly, including for arbitrarily small $|r|$.

Off this neighborhood of $Z_c$, \eqref{eq:lower} and compactness
give $F_{g_\tau}\geq b_3\tau^4$ for some $b_3>0$. Indeed within
the tube the two quantities $|\eta|$ and $|\omega|$ cannot both
approach zero there, since $w_\tau$ tends uniformly to zero.
The change under \eqref{eq:expand-r} is bounded by $A_2|r|$.
Decreasing $c_0$ if necessary gives $F_{\tau,r}^\sharp\geq
b_3\tau^4/2$ on this complement.

For the upper bound take any point of $Z_c$. Equations
\eqref{eq:sharp} and \eqref{eq:at-center} give
\[
 F_{\tau,r}^\sharp=\kappa r^2\tau^3+O(r^2\tau^4).
\]
Since $r^2\tau^3\leq c_0^2\tau^{11}$, this upper bound is smaller
than the bound on the complement for small $\tau$. Combining it with
\eqref{eq:final-bound} and dividing by two gives \eqref{eq:min}.
The change of planes is bijective, so the minimum is over
all planes for $g_{\tau,r}$. Finally $\frac89+O(\tau)>0$ on one
common interval of positive $\tau$. Together with
Lemma~\ref{lem:realize} this proves the theorem.
\end{proof}

\section{Comparison of the limiting metrics}\label{sec:comparison}

The background in \eqref{eq:family} can be distinguished from the
one in \cite[\S 3]{BH}, \cite[(2.2)--(2.3)]{LP} and
\cite[Theorem 1.1]{DHL} by the geometry of its flat tori. Deng, Hu
and Li \cite[\S 11.4]{DHL} recover the Cheeger parameter using the
area of a diagonal sphere and the distance between the two diagonal
spheres. We give a calculation on one flat torus.

\begin{prop}\label{prop:limit}
Let $\alpha>0$ and $t\geq0$ be fixed with $t\ne1/2$. There is a
$C^0$ neighborhood of $\alpha G_t$ in the space of smooth metrics
such that, for all sufficiently small $|\tau|,|r|$, the metric
$g_{\tau,r}$ is not homothetic to any metric in this neighborhood.
Here homothety allows pullback by an arbitrary diffeomorphism and
multiplication by a positive constant.
\end{prop}

\begin{proof}
For $t>0$, the points at which there is more than one plane of zero
curvature form the set $\Delta=\{(x,y):x=\pm y\}$ by
Proposition~\ref{prop:zeros}. For $t=0$ this set is all of $M$.
A homothety between two positive-parameter backgrounds must carry
$\Delta$ to $\Delta$. It must also carry a whole $T_m$ to a torus
of the same type. Indeed the ambient exponential of any one of its
tangent planes is the entire torus by total geodesicity and
completeness. Homotheties intertwine the exponential maps.

Consequently the two circles in $\Delta\cap T_m$ are intrinsically
marked up to interchange. In the angular coordinates each has
velocity $(1,1)$ and primitive period $2\pi$. Denoting either circle
by $D$, we get from \eqref{eq:gamma-t}
\[
 \frac{\operatorname{length}_{G_t}(D)^2}
      {\operatorname{area}_{G_t}(T_m)}
 =\frac{(2\pi)^2\,2/(1+2t)}{(2\pi)^2/\sqrt{1+2t}}
 =\frac{2}{\sqrt{1+2t}} .
\]
This ratio determines $t$ and is invariant under rescaling. In
particular it is $\sqrt2$ for $g_\star$ and $2/\sqrt3$ for
$\frac12G_1$.

If the assertion failed, there would be metrics $h_i$ converging
uniformly to $h=\alpha G_t$ and diffeomorphisms $\phi_i$ satisfying
$\phi_i^*h_i=c_i g_{\tau_i,r_i}$, where $c_i>0$ and
$(\tau_i,r_i)\to(0,0)$. In dimension four,
\[
 c_i^2=\frac{\vol(h_i)}{\vol(g_{\tau_i,r_i})}
            \longrightarrow\frac{\vol(h)}{\vol(g_\star)}>0 .
\]
Let $c'=\lim c_i$. The maps and their inverses have a common
Lipschitz bound for $g_{\rm rd}$, by uniform equivalence of the
metrics. By the Arzel\`a--Ascoli theorem we can pass to a subsequence
converging uniformly in both directions to inverse maps. Uniform
convergence of the metrics implies uniform convergence of distances
by comparison of curve lengths. Hence the limit satisfies
$d_h(\phi x,\phi y)=\sqrt{c'}\,d_{g_\star}(x,y)$.

To see that $\phi$ is smooth, use squared distances to four nearby
points as coordinates on the target. Taking the points in four
orthogonal directions gives independent differentials. Their pullbacks
are constant multiples of squared distances to the preimages, which
are smooth near the source point if the radii are chosen sufficiently
small in both metrics. Applying the same argument to the inverse
gives a diffeomorphism. Taking speeds of curves gives
$\phi^*h=c'g_\star$, contrary to the preceding calculation.
\end{proof}

In particular, let $h_s$ tend to $\frac12G_1$ or to the round product
as $s\to0$. For all sufficiently small $|s|$, $|\tau|$ and $|r|$,
chosen independently, $h_s$ and $g_{\tau,r}$ belong to distinct
homothety classes.

\end{document}